\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[2]
\title{Two common spectral neighbours among complete multipartite graphs with isolates}
\author{Zhihan Wang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the first two neighbours of a balanced complete tripartite
graph among complete multipartite graphs with any number of isolated
vertices, at every part size at least three. The first neighbour moves
one vertex from one part to another. The second makes one vertex
isolated. Both are unique up to isomorphism and are the same for every
strictly increasing convex loss summed over the ordered adjacency
eigenvalues. We give the exact second loss and a sharp lower bound,
uniform in the part size, after the first neighbour is removed.
The argument also gives the same two neighbours for every norm invariant
under coordinate permutations and sign changes. A Lean formalization
verifies the convex-loss theorem starting from adjacency matrices.
\end{abstract}

\noindent\textbf{Keywords}\quad adjacency spectrum, complete multipartite graph,
spectral distance, convex loss, symmetric norm.\par
\noindent\textbf{2020 Mathematics Subject Classification}\quad 05C50.

\section{Two neighbours for many losses}

Consider the graph $T=K_{n,n,n}$, where $n\geq 3$ is an integer.
Which changes to $T$ disturb its adjacency spectrum the least?
We allow all graphs on $3n$ vertices whose non-isolated vertices induce
a complete multipartite graph. Write $\mathcal C_n$ for this class,
including the edgeless graph. The number and sizes of the parts are
free. We compare isomorphism classes and exclude $T$ itself when
ranking its neighbours.

The choice of comparison class matters. Abdollahi and Zakeri
\cite{AZ} proposed $K_{n-1,n,n+1}$ as the nearest graph in the
unrestricted problem for two spectral distances, for $n\geq4$.
Jovanovi\'c, Sedlar and \v{S}krekovski \cite{JSS} disproved both
conjectures. Subsequent work on the unrestricted problem includes
the manuscripts \cite{Daksh,Fang,Murakami}.
For $\mathcal C_n$, Lemma~18 of \cite{JSS} excludes all but
three parts when the squared Euclidean distance is below one.
Theorem~19 there treats fixed integer offsets $a_i$ in the part sizes
$n+a_i$. Its leading term
\[
 \frac59\left(\sum_{i=1}^3 a_i\right)^2+
 \frac13\sum_{i=1}^3 a_i^2
\]
gives $2/3$ for $(-1,0,1)$ and $8/9$ for $(-1,0,0)$.
The latter choice leaves one vertex isolated. Comparing these leading
terms does not rank the competitors for a given $n$. We give a finite
comparison which allows the number and sizes of the parts to vary
with $n$.

Write $\lambda_1(G)\leq\cdots\leq\lambda_{3n}(G)$ for the adjacency
eigenvalues with multiplicity. Set
\[
 x_i(G)=|\lambda_i(G)-\lambda_i(T)|,\qquad
 D_f(G)=\sum_{i=1}^{3n} f(x_i(G)).
\]
We assume that $f:[0,\infty)\to\mathbb R$ is strictly increasing and
convex with $f(0)=0$. In particular, $f(t)=t^p$ gives the $p$th power
of the usual spectral $\ell_p$ distance for every real $p\geq1$.
Put
\[
 A=K_{n-1,n,n+1},\qquad
 B=K_{n-1,n,n}\sqcup K_1,\qquad
 d_n=\frac{3n-\sqrt{9n^2-8n}}{2}.
\]

\begin{theorem}\label{thm:main}
For every $G\in\mathcal C_n$ isomorphic to none of $T,A,B$,
\begin{equation}\label{eq:main}
 D_f(A)<2f(2/3)<D_f(B)=2f(d_n)<2f(3/4)<D_f(G).
\end{equation}
Thus $A$ and $B$ are respectively the unique first and second
neighbours up to isomorphism. For each fixed $f$ and every $M\geq3$,
the infimum of $D_f(G)$ over all $n\geq M$ and all
$G\in\mathcal C_n$ other than $T$ and $A$ up to isomorphism
is $2f(2/3)$, and it is not attained.
If the number of nonempty parts of the core differs from three, then
\begin{equation}\label{eq:extra}
 D_f(G)\geq f(1)+3f(1/3).
\end{equation}
\end{theorem}

For the squared Euclidean loss the two separators in \eqref{eq:main}
are $8/9$ and $9/8$, and \eqref{eq:extra} gives $4/3$.
We make no optimality claim for the second separator.
The key statistic in the proof is the sum of the two largest
coordinates of $x(G)$. Controlling this sum also gives a norm
comparison in Corollary~\ref{cor:gauge}.

\section{The spectrum and the two candidates}

\begin{lemma}\label{lem:quotient}
Suppose $G$ has $r\geq2$ nonempty parts of sizes $a_1,\ldots,a_r$
and any remaining vertices are isolated. There are exactly $r$
nonzero adjacency eigenvalues, each of absolute value at least one.
They are the eigenvalues of the matrix $Q$ with zero diagonal and
$Q_{ij}=a_j$ for $i\ne j$.
\end{lemma}

\begin{proof}
Let $U_{vi}$ indicate membership of $v$ in part $i$, and let $W_{iv}$
indicate that $v$ lies in a part different from $i$. Isolated vertices
give zero rows of $U$ and zero columns of $W$. The adjacency matrix is
$UW$, while $WU=Q$. The determinant identity for rectangular products
gives $\chi_{UW}(t)=t^{3n-r}\chi_Q(t)$.

In particular all roots of $\chi_Q$ are real. For $Qz=tz$ with
$z\ne0$, write $S=\sum_i a_i z_i$. Then $(a_i+t)z_i=S$ for each $i$.
If $|t|<1$, every $a_i+t$ is positive, so $S\ne0$. Substituting
$z_i=S/(a_i+t)$ into the sum for $S$ gives
\[
 1=\sum_i\frac{a_i}{a_i+t}>\frac r2,
\]
a contradiction. This argument also covers repeated sizes.
\end{proof}

For three parts $1\leq a\leq b\leq c$ the nonzero eigenvalues have
sum zero and product $2abc>0$. Write them as $-z,-y,y+z$, where
$0<y\leq z$. Expanding the three by three determinant gives
\begin{equation}\label{eq:cubic}
 P(t)=(t+y+z)(t-y)(t-z)=t^3-(ab+bc+ca)t+2abc.
\end{equation}
Since $P(b)=b(b-a)(b-c)\leq0$, we have $y\leq b\leq z$.
The only nonzero entries of the spectrum of $T$ are $-n,-n,2n$.
Consequently the only possible nonzero discrepancies for a three-part
graph are
\begin{equation}\label{eq:uvw}
 u=|n-y|,\qquad v=|n-z|,\qquad w=|2n-y-z|.
\end{equation}

\begin{lemma}\label{lem:AB}
Up to permutation and trailing zeros the discrepancies of $A$ are
$(p,q,p-q)$ for some $0\leq q\leq p<2/3$. Those of $B$ are
$(d_n,d_n,0)$, where $2/3<d_n<3/4$.
\end{lemma}

\begin{proof}
For $A$, the middle part has size $n$. Evaluation in \eqref{eq:cubic}
gives $P(n\pm 2/3)=n/3\pm26/27>0$. As $y\leq n\leq z$,
this implies $n-2/3<y\leq n\leq z<n+2/3$. Thus $u,v<2/3$ and
$w=|u-v|$. Take $p=\max(u,v)$ and $q=\min(u,v)$.

For $B$, the polynomial factors as
$(t-n)(t^2+nt-2n(n-1))$. Its two positive roots are $z=n$
and $y=n-d_n$. Indeed $d_n$ is the smaller root of
$d(3n-d)=2n$. The left side is strictly increasing on $[0,1]$
and takes values strictly below and above $2n$ at $2/3$ and $3/4$,
respectively. Substitution in \eqref{eq:uvw} proves the claim.
\end{proof}

\section{A gap in two coordinates}

\begin{lemma}\label{lem:three}
If a three-part graph in $\mathcal C_n$ is isomorphic to none of
$T,A,B$, then two discrepancies have sum greater than $3/2$.
\end{lemma}

\begin{proof}
Suppose all pair sums in \eqref{eq:uvw} are at most $3/2$.
The inequalities $u\leq v+w$ and $v\leq u+w$ imply $u,v\leq1$.
For instance $3u\leq2u+v+w\leq3$. Hence the integer
$b\in[y,z]$ belongs to $\{n-1,n,n+1\}$.

If $b=n-1$, then $y=n-1$, so $v,w\leq 1/2$ force $z=n+1/2$.
If $b=n+1$, then $z=n+1$, so $u,w\leq1/2$ force $y=n-1/2$.
In either case $4(y^2+yz+z^2)=12n^2\pm6n+3$ is odd.
By \eqref{eq:cubic} it equals $4(ab+bc+ca)$, a contradiction.

We have $b=n$. The bound $a+b+c\leq3n$ and the three exclusions
give $a\leq n-2$. If $c=n$, the factorization
$P(t)=(t-n)(t^2+nt-2an)$ gives $z=n$ and $y(y+n)=2an$.
Since $(n-3/4)(2n-3/4)>2n(n-2)$, we have $y<n-3/4$,
contrary to $u+w\leq3/2$.
If $c>n$, evaluating \eqref{eq:cubic} at $n$ and using $u+v\leq3/2$
gives
\[
 2n\leq n(n-a)(c-n)=(n+y+z)uv
 \leq (3n+3/2)\frac9{16}<2n.
\]
Here $y\leq n$ and $z\leq n+3/2$. The last inequality holds for all
$n\geq3$.
\end{proof}

\begin{lemma}\label{lem:other}
For a graph in $\mathcal C_n$ with a number of nonempty parts
different from three, two discrepancies have sum greater than $3/2$.
In addition, \eqref{eq:extra} holds.
\end{lemma}

\begin{proof}
Call positions $1,2,3n$ the extreme positions and the remaining
positions the middle. If $r\leq2$, at least one extreme position has
eigenvalue zero, so one discrepancy is at least $n$.
This includes the edgeless graph. By convexity,
$f(n)\geq2f(1)$ and $3f(1/3)\leq f(1)$, proving both claims.

For $r\geq4$, Lemma~\ref{lem:quotient} guarantees at least one
nonzero middle entry. If there are at least two, they give two
discrepancies of size at least one, which again suffices.
Otherwise $r=4$. Let $t$ be the unique nonzero middle eigenvalue,
let $u,v,w$ now denote the eigenvalues in the extreme positions, and
put $e_1=|-n-u|$, $e_2=|-n-v|$ and $e_3=|2n-w|$.
As $u+v+w+t=0$, the triangle inequality gives
$e_1+e_2+e_3\geq |t|\geq1$. Jensen's inequality proves
\[
 D_f(G)=f(|t|)+\sum_{i=1}^3 f(e_i)\geq f(1)+3f(1/3).
\]

It remains to prove the pair bound. Suppose $e_i+|t|\leq3/2$ for
each $i$. Then $e_i\leq1/2$, and
\[
 |t|\leq e_1+e_2+e_3\leq9/2-3|t|,\qquad |t|\leq9/8.
\]
Order the part sizes as $a\leq b\leq c\leq d$. We have $u,v<0<w$
and $uvwt=\det Q=-3abcd$, since
$Q=(J_4-I_4)\operatorname{diag}(a,b,c,d)$ for the all-ones matrix $J_4$. Hence $-9/8\leq t\leq-1$.

We claim that $a=b=1$. Indeed, if $b\geq2$, then $t+b,t+c,t+d$
are positive. Expanding $\chi_Q(t)$ by multilinearity in the columns
of $tI-Q=\operatorname{diag}(t+a,t+b,t+c,t+d)-\mathbf1(a,b,c,d)$
and dividing by $(t+b)(t+c)(t+d)$ yields
\[
 t=(t+a)\left(\frac b{t+b}+\frac c{t+c}+\frac d{t+d}\right).
\]
Only terms using at most one column of the rank-one matrix survive.
Each fraction is positive and at most $5/2$, and $t+a\geq-1/8$.
Thus the right side is at least $-15/16$, which is impossible.
This proves the claim.

Now $w=-u-v-t\geq2n$ and $c+d\leq3n-2$. Estimating the same
determinant from both sides gives
\[
  2n(n-1/2)^2\leq |uvwt|=3cd\leq\frac34(3n-2)^2
  <2n(n-1/2)^2 .
\]
For the last inequality, the difference of the rightmost two bounds,
larger minus smaller, is $2s^3+37s^2/4+11s+3/4$ with $s=n-3$.
This contradiction finishes the proof.
\end{proof}

\section{From two coordinates to all losses}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The three graphs $T,A,B$ are pairwise nonisomorphic. For example,
$B$ has an isolated vertex and only $T$ is regular.
On $[0,2/3]$ the graph of $f$ lies below the chord joining its
endpoint values. With $p,q$ as in Lemma~\ref{lem:AB},
\[
 D_f(A)=f(p)+f(q)+f(p-q)
 \leq \tfrac32\bigl(p+q+(p-q)\bigr) f(2/3)<2f(2/3).
\]
The formula for $B$ and both inequalities involving $d_n$ follow from
the same lemma. For every remaining graph, Lemmas~\ref{lem:three}
and~\ref{lem:other} give two discrepancies $s,t$ with $s+t>3/2$.
As $f$ is nonnegative,
\[
 D_f(G)\geq f(s)+f(t)\geq2f\bigl((s+t)/2\bigr)>2f(3/4).
\]
Finally $d_n-2/3=d_n^2/(3n)$ tends to zero. Continuity of $f$ at
the interior point $2/3$ shows that the graphs $B$ approach
$2f(2/3)$ from above on every tail. Equation~\eqref{eq:main}
precludes equality.
\end{proof}

The same pair bound controls losses that do not split into a sum over
coordinates. We call a norm on $\mathbb R^{3n}$ symmetric if it is
invariant under coordinate permutations and independent sign changes.

\begin{corollary}\label{cor:gauge}
Let $N$ be any symmetric norm, normalized by
$N(1,1,0,\ldots,0)=1$. Under the assumptions of
Theorem~\ref{thm:main},
\[
 N(x(A))<2/3<N(x(B))=d_n<3/4<N(x(G)).
\]
In particular the first two neighbours are the same for
the maximum absolute spectral discrepancy.
\end{corollary}

\begin{proof}
For $A$, the decomposition
$(p,q,p-q)=q(1,1,0)+(p-q)(1,0,1)$, padded with zeros,
gives $N(x(A))\leq p$. For $B$, homogeneity gives the equality.
For $G$, write its discrepancies in an order $(s,t,z)$ with
$s+t>3/2$, where $z$ denotes the remaining coordinates.
The two vectors $(s,t,z)$ and $(t,s,-z)$ have the same norm.
Their average has norm $(s+t)/2$, so the triangle inequality gives
the required strict lower bound.
\end{proof}

\section{Formal verification}

The accompanying Lean 4 file \texttt{MultipartiteStandalone.lean}
proves Theorem~\ref{thm:main}. A vertex is given either a part label or
no label. Two vertices are adjacent precisely when both labels are
present and different. The spectrum is the sorted multiset of real
roots of the adjacency characteristic polynomial. Symmetry ensures
that its length equals the order of the graph.

In the namespace \texttt{MultipartiteGap}, the declaration
\texttt{statement\_from\_adjacency} gives \eqref{eq:main} from this
adjacency condition. The declarations \texttt{nearest\_iff} and
\texttt{second\_nearest\_iff} identify the minimizers up to isomorphism.
The remaining assertions are \texttt{sharp\_threshold} and
\texttt{nontripartite\_bound}. Corollary~\ref{cor:gauge} is a separate paper proof and is
outside the scope of the Lean file.
We used Lean~4.33.1 with Mathlib at commit \texttt{0df444a360ea}.
The local declarations were also replayed with \texttt{leanchecker}.
No numerical computation is required for the proofs.

\section*{Use of generative AI}

OpenAI Codex was used to search the literature. It developed the
mathematical arguments, identified the second neighbour through
numerical exploration, and generated the Lean formalization, the
numerical checks and the initial text of this manuscript.
The formal verification establishes the stated Lean results relative
to the imported libraries. It does not determine priority or
independently check the bibliographic claims.

\end{document}